\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two-hidden-layer ReLU networks of polynomial size are hard to learn on Gaussian inputs if Learning with Rounding is hard},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\rnd}[1]{\lfloor #1\rceil}
\newcommand{\thres}{\mathrm{thres}_q}
\newcommand{\Var}{\mathrm{Var}}

\title{Two-hidden-layer ReLU networks of polynomial size are hard to learn on Gaussian inputs if Learning with Rounding is hard}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Learning two-hidden-layer ReLU networks of polynomial size and weights on Gaussian inputs in $\R^n$, to squared loss $1/100$, is as hard as decision Learning with Rounding with polynomial modulus $q$ (LWR: telling samples $(x,\rho(w\cdot x))$, with $\rho$ rounding $\Z_q$ to $\Z_p$, from samples with independent uniform labels or, for prime $q$, labels $\rho(u)$, $u$ uniform): a polynomial-time learner with efficiently evaluable hypotheses gives a polynomial-time distinguisher, without padding the dimension. Running times are counted in the real-number model (real arithmetic at unit cost), with the interval end points of the construction given and exact sampling of a standard Gaussian conditioned on an interval; the note also bounds the effect of an approximate sampler. For prime $q$, every statistical-query learner (seeing only averages up to error $\tau$) needs at least $\tau^2(q^{n-1}/4-10^4)$ queries; for composite $q$ divisible by $p$ (under a tie condition) and for lifted parities the bounds are exponential in $n$ too. We use the compressed Daniely--Vardi lift of Chen, Gollakota, Klivans and Meka with a new readout: a one-hidden-layer ReLU gate that returns the label at integer inner sums and $0$ on a bounded interval when a mask is on.
\end{abstract}

\section{Introduction}

Write $\sigma(t)=\max(0,t)$. A \emph{two-hidden-layer ReLU network} on $\R^n$ is a function
\[
F(z)=W_2\,\sigma\big(W_1\,\sigma(W_0z+b_0)+b_1\big)+b_2
\]
with real matrices $W_0,W_1,W_2$ and vectors $b_0,b_1,b_2$, where $\sigma$ acts coordinatewise. Its \emph{units} are the coordinates of the two inner applications of $\sigma$, the argument of $\sigma$ at a unit is its \emph{pre-activation}, and its \emph{weights and biases} are the entries of the $W_i$ and $b_i$. A learner sees independent samples $(z,F(z))$ with $z\sim N(0,I_n)$ and must output a hypothesis $\hat f$ with small squared loss $\E_z[(\hat f(z)-F(z))^2]$.

Lower bounds for this task delimit what any provable learning algorithm for small networks on Gaussian inputs can achieve. Chen, Gollakota, Klivans and Meka \cite{CGKM22} proved that this task is hard for networks of polynomial size, refining a lifting procedure of Daniely and Vardi \cite{DV21}. Their cryptographic result \cite[Theorem~5.1]{CGKM22} starts from the Learning with Rounding problem (LWR, defined below: telling rounded inner products with a secret vector from labels independent of the sample) of Banerjee, Peikert and Rosen \cite{BPR12} in dimension $n$ with polynomial moduli: for a constant $c>0$ and $d'=n^{\log^c n}$, a $\mathrm{poly}(d')$-time learner for $\mathrm{poly}(d')$-size two-hidden-layer ReLU networks over $N(0,I_{d'})$ up to squared loss $1/\mathrm{poly}(d')$ gives an algorithm for LWR with running time $2^{\Theta(\log^{1+c}n)}$; by \cite[Remark~5.2]{CGKM22} the running time can be made as mildly super-polynomial as one likes. Their statistical-query bound \cite[Theorem~4.1]{CGKM22} is $\Omega(2^{2^{(\log d)^{\alpha}}}\tau^2)$ queries of tolerance $\tau\ge2^{-(\log d)^{2-\alpha}}$ for a fixed $\alpha\in(0,1)$ and squared loss $1/\mathrm{poly}(d)$. Both rest on a lifted class of networks of size $d^{\Theta(m)}$ for a slowly growing $m$ \cite[Theorem~3.3]{CGKM22}, made polynomial by padding the dimension to $d^m$ \cite[Corollary~3.4]{CGKM22}.

This note gives a lifted class of polynomial size in the original dimension. In \cite{CGKM22} the padding to dimension $d'=n^{\log^cn}$ makes the resulting LWR algorithm super-polynomial; here the dimension is $n$, a polynomial-time learner then gives a polynomial-time algorithm for LWR, at constant loss, and the statistical-query bounds become exponential in the dimension.

\paragraph{Learning with Rounding.} Let $2\le p<q$ be integers. For an integer $t$ put
\[
\rho(t)=\frac1p\Big(\rnd{\tfrac pq\,(t\bmod q)}\bmod p\Big)\in\tfrac1p\Z_p=\{0,\tfrac1p,\dots,\tfrac{p-1}p\},
\]
where $\rnd{\cdot}$ is the nearest integer under a fixed rule for ties. So $\rho(t)$ is $(t\bmod q)/q$ rounded to a multiple of $\frac1p$ and read modulo $1$; for example, for $q=7$ and $p=3$ the values $p\rho(t)$, $t=0,\dots,6$, are $0,0,1,1,2,2,0$. We identify $\Z_q$ with $\{0,\dots,q-1\}$. For $w\in\Z_q^n$ put $f_w(x)=\rho(w\cdot x)$ for $x\in\Z_q^n$, with $w\cdot x$ computed in the integers. In an \emph{LWR sample} $(x,y)$ the secret $w$ is uniform on $\Z_q^n$ and is the same for all samples, $x$ is uniform on $\Z_q^n$ and $y=f_w(x)$. In a \emph{null sample} for a probability law $\nu$ on $[0,1]$, $x$ is uniform on $\Z_q^n$ and $y\sim\nu$ is independent of $x$. A distinguisher accepts or rejects a list of independent samples; its \emph{advantage} against $\nu$ is the probability that it accepts LWR samples minus the probability that it accepts null samples. Two null laws are in use: the uniform law on $\frac1p\Z_p$ (\cite[Definition~1]{BPR12}; \cite[Section~2.3]{CGKM22}) and the law of $\rho(U)$ for $U$ uniform on $\Z_q$ (the null law of \cite[Definition~2.8]{AKPW13}, where rounding is down rather than to the nearest integer). Throughout, $U$ denotes a uniform element of $\Z_q$ and $V_{p,q}=\Var(\rho(U))$.

\begin{theorem}\label{thm:main}
Let $n\ge1$ and $2\le p<q$ be integers, and put $M=(q-1)^2n$.
\begin{enumerate}[(i)]
\item For every $w\in\Z_q^n$ the function $F_w\colon\R^n\to[0,1)$ of Definition~\ref{def:lift} (Section~\ref{sec:lift}) is a two-hidden-layer ReLU network with $6(q-1)n$ units in the first hidden layer and $M^2+M+2$ units in the second, and with every weight and bias at most $\max\{\frac34M^2+\frac43,\ 26qn(1+\sqrt{2\ln q})\}$ in absolute value.
\item Let $\nu$ be the uniform law on $\frac1p\Z_p$, or, when $q$ is prime, the law of $\rho(U)$, and let $m\ge1$ be an integer. Suppose an algorithm $\mathcal A$ that halts on every input, given $m$ independent samples $(z,F_w(z))$ with $z\sim N(0,I_n)$, outputs, for every $w\in\Z_q^n$, with probability at least $2/3$ a hypothesis $\hat f\colon\R^n\to\R$ with $\E_z[(\hat f(z)-F_w(z))^2]\le 1/100$. Then there is a distinguisher $\mathcal B$ that takes $m+11000n$ samples, runs $\mathcal A$ once, evaluates its hypothesis at $11000n$ points, and has advantage at least $2/3-2e^{-2n}$ against $\nu$.
\item Besides running $\mathcal A$ and evaluating its hypothesis, $\mathcal B$ draws $(m+11000n)n$ standard Gaussians conditioned on an interval and performs $O((m+n)nq+q^2n)$ arithmetic operations.
\end{enumerate}
\end{theorem}

In particular, for $p<q\le\mathrm{poly}(n)$: if no polynomial-time algorithm with polynomially many samples has advantage bounded away from $0$ against $\nu$, then no polynomial-time algorithm learns two-hidden-layer ReLU networks on $\R^n$ with $O(q^4n^2)$ units and weights $O(q^4n^2)$ over $N(0,I_n)$ to squared loss $1/100$ with success probability $2/3$ and a hypothesis that can be evaluated in polynomial time.

\paragraph{Scope.} The reduction holds for every $n\ge1$ and every $2\le p<q$; the learner must succeed for every $w$, at squared loss $1/100$, with probability $2/3$. The running time of $\mathcal B$ is counted in the real-number model, with the interval end points of Section~\ref{sec:lift} given and exact sampling of a Gaussian conditioned on an interval (arithmetic on real numbers at unit cost; the remark after the proof of Theorem~\ref{thm:main} bounds the effect of an approximate sampler). The hardness of learning is conditional on the hardness of LWR with an arbitrary polynomial number of samples; for that regime \cite[Section~2.3]{CGKM22} records that reductions from Learning with Errors at polynomial modulus were known only for a bounded number of samples. Against the uniform null law the assumption can hold only for the moduli of Proposition~\ref{prop:bias}. The theorem does not give hardness for one-hidden-layer networks.

\begin{proposition}\label{prop:bias}
Let $2\le p<q$. The law of $\rho(U)$ is uniform on $\frac1p\Z_p$ if and only if $p$ divides $q$ and either $q/p$ is odd or the tie rule rounds every tie up, or every tie down. In every other case there is a distinguisher that takes $8p^2q^2n$ samples, counts one label, and has advantage at least $1-2^{-n}\log_2 q-4e^{-4n}$ against the uniform law on $\frac1p\Z_p$.
\end{proposition}

So for $q\le\mathrm{poly}(n)$ the hardness assumption against the uniform null law can hold only when $\rho(U)$ is uniform, and then the two null laws coincide. For prime $q$ the assumption to use is the one against the law of $\rho(U)$.

\begin{definition}\label{def:sq}
Let $\mathcal C$ be a class of functions $\R^d\to[0,1]$. A \emph{statistical-query learner} of $\mathcal C$ with $Q$ queries of tolerance $\tau\in(0,1]$ is a possibly randomized algorithm that asks at most $Q$ queries $\varphi\colon\R^d\times\R\to[-1,1]$ and then outputs a hypothesis $\hat f\colon\R^d\to\R$. An oracle is \emph{valid} for a target $F\in\mathcal C$ if each of its answers is within $\tau$ of $\E_{z\sim N(0,I_d)}[\varphi(z,F(z))]$; it may choose its answers depending on all earlier queries. The learner must, for every $F\in\mathcal C$ and every oracle valid for $F$, output with probability at least $2/3$ over its own coins a hypothesis with $\E_z[(\hat f(z)-F(z))^2]\le1/100$.
\end{definition}

\begin{theorem}\label{thm:sq}
Let $d=n\ge1$, and consider a statistical-query learner, with $Q$ queries of tolerance $\tau\in(0,1]$, of the class named in each part.
\begin{enumerate}[(a)]
\item Let $q\ge3$ be prime and $2\le p<q$. For the class $\{F_w:w\in\Z_q^n\}$,
\[
Q\ \ge\ \tau^2\Big(\frac{q^{d}}{3(q+1)}-10^4\Big)\ \ge\ \tau^2\Big(\frac{q^{d-1}}4-10^4\Big).
\]
\item Let $q$ be composite, let $p$ divide $q$ with $2\le p<q$, let every tie be rounded up, or every tie down, if $q/p$ is even, and let $n\ge2$. For the class $\{F_w:w\in\Z_q^n\}$,
\[
Q\ \ge\ \tau^2\Big(\frac{2\,\mu^{\,d-1}}{9\,\omega(p)}-10^4\Big),\qquad \mu=\min_{r\mid p,\ r\ \mathrm{prime}} r^{\,v_r(q/p)+1}\ \ge2,
\]
where $\omega(p)$ is the number of primes dividing $p$ and $v_r$ is the $r$-adic valuation.
\item For the class of the $2^d$ lifted parities $F_J$, $J\subseteq\{1,\dots,d\}$, of Definition~\ref{def:lift} (parities of the interval indices of the coordinates in $J$), which have $d^2+7d+2$ units, $Q\ge c_0\,2^d\min(\tau,\tfrac1{100})^2-1$, where $c_0>0$ is the absolute constant of Theorem~\ref{thm:parity}.
\end{enumerate}
\end{theorem}

The proofs give $9291$ in (a) and $5591$ in (b) in place of $10^4$. In (b), $\mu=q$ when $q$ is a power of the prime $p$, and $\mu$ is the least prime factor of $p$ when $p$ and $q/p$ are coprime. The bounds in (a) and (b) hold for every $q$ in the stated range; the networks have polynomial size and weights when $q\le\mathrm{poly}(d)$. Composite $q$ not divisible by $p$ is not covered.

\paragraph{Idea of the proof.} Cut the real line into $q$ intervals of Gaussian probability $1/q$, and let $x_j\in\Z_q$ be the index of the interval that contains $z_j$; for $z\sim N(0,I_n)$ the vector $x$ is uniform on $\Z_q^n$, so a network that computes $f_w(x)$ from $z$ turns LWR samples into Gaussian samples. A ReLU network is continuous, so it must err near the interval boundaries. The lift of \cite{CGKM22} computes two sums of one-hidden-layer functions of the coordinates of $z$: an approximation $S(z)$ of the inner sum $w\cdot x$, and a mask $u(z)\ge0$ that is at least $1$ whenever some coordinate is so close to an interval boundary that $S(z)$ may differ from $w\cdot x$. A readout must return $\rho(S)$ when $u=0$ and $S$ is an integer, and $0$ when $u\ge1$, whatever real value $S$ then has. We build it from ReLU units of the pair $(u,S)$: for each candidate value $S_0\ge1$ there are $S_0$ units with sign $+$ and $S_0$ with sign $-$. At a positive integer offset $S_0-S$ every active unit of one sign has the same pre-activation as a unit of the other sign, so they cancel; at offset $0$ one unit is left; and every pre-activation is at most $1-u$ for all real $S$ in the interval that contains every value of $S(z)$. The lifted network then equals $f_w(x)$ times a mask factor at \emph{every} point (Lemma~\ref{lem:exact}), so samples and statistical queries transfer with no exceptional event.

\paragraph{Credit and priority.} The lift is due to Daniely and Vardi \cite{DV21}; its compressed form with one extra hidden layer, the functions $N_1$ and $N_2$ of Section~\ref{sec:lift}, the choice of LWR, the reduction and the simulation of queries are due to Chen, Gollakota, Klivans and Meka \cite[Sections~3--5]{CGKM22}. The first arXiv version of \cite{CGKM22} (February 2022) stated a polynomial-time reduction and an exponential statistical-query bound, with a readout lemma stated for integer values of the inner sum; version~3 uses the readout of size $d^{\Theta(m)}$. In the lift the inner sum is not an integer when a coordinate lies near an interval boundary, and the readout must vanish there too; Lemma~\ref{lem:gate}(b) provides this. The variance argument behind Lemma~\ref{lem:pairwise} is that of \cite[Appendix~C]{CGKM22}, attributed there to Bogdanov. The parity bound, Theorem~\ref{thm:parity}, is quoted from \cite[Theorem~4.3]{CGKM22}, who cite \cite{Kea98,BFJKMR94}. To our knowledge, the gate of Lemma~\ref{lem:gate}, and with it a proof of Theorems~\ref{thm:main} and~\ref{thm:sq}, has not appeared before.

\section{The gate}\label{sec:gate}

For integers $k\ge1$ and real $\theta$ put
\[
A_k(\theta)=(3k-2)\theta-3k^2+4k,\qquad B_k(\theta)=(3k-1)\theta-3k^2+2k+1 .
\]
Both are increasing in $\theta$, with slopes $3k-2\ge1$ and $3k-1\ge2$. The gate (Lemma~\ref{lem:gate}) uses, for each candidate value $S_0$ of the inner sum $S$, units $\sigma(A_k(S_0-S)/P-u)$ with sign $+$ and $\sigma(B_k(S_0-S)/P-u)$ with sign $-$. The numbers are chosen so that at a positive integer offset $\theta=S_0-S$ the $k$-th unit with sign $+$ and the $(\theta+1-k)$-th unit with sign $-$ have the same pre-activation, and at $\theta=0$ only the unit with sign $+$ and $k=1$ is active. For example, the values $(A_1,B_1,A_2,B_2)$ are $(1,0,-4,-7)$ at $\theta=0$, $(2,2,0,-2)$ at $\theta=1$ and $(3,4,4,3)$ at $\theta=2$.

\begin{lemma}[pairing]\label{lem:pair}
Let $T\ge1$ be an integer.
\begin{enumerate}[(i)]
\item $A_1(0)=1$, and the other $2T-1$ numbers among $A_k(0),B_k(0)$, $1\le k\le T$, are at most $0$.
\item For every integer $m$ with $1\le m\le T$: $A_k(m)=B_{m+1-k}(m)$ for $1\le k\le m$, and $A_k(m)\le0$, $B_k(m)\le0$ for $m<k\le T$.
\item For every integer $\theta\le-1$ and every $1\le k\le T$: $A_k(\theta)\le0$ and $B_k(\theta)\le0$.
\item $P(T):=\max_{1\le k\le T}\max\{A_k(T),B_k(T)\}$ satisfies $\frac34T^2<P(T)\le\frac34T^2+\frac43$ and $P(T)\ge T+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $A_1(0)=1$, $B_1(0)=0$, and for $k\ge2$: $A_k(0)=k(4-3k)\le-4$ and $B_k(0)=-3k^2+2k+1\le-7$.

(ii) We have $A_k(k-1)=2-k$ and $B_k(k-1)=2-2k$, both at most $0$ for $k\ge2$. If $m<k$, then $k\ge2$ and $m\le k-1$, so $A_k(m)\le A_k(k-1)\le0$ and $B_k(m)\le B_k(k-1)\le0$ by monotonicity. For $1\le k\le m$ and $j=m+1-k$, expanding gives $B_j(m)=(3m+2-3k)m-3(m+1-k)^2+2(m+1-k)+1=3km-2m-3k^2+4k=A_k(m)$.

(iii) $A_k(\theta)\le A_k(0)-(3k-2)\le0$ and $B_k(\theta)\le B_k(0)-(3k-1)<0$, by (i).

(iv) As functions of a real $k$, $A_k(T)=-3k^2+(3T+4)k-2T$ and $B_k(T)=-3k^2+(3T+2)k-T+1$ are concave quadratics with maxima $(3T+4)^2/12-2T=\frac34T^2+\frac43$, at $k=(3T+4)/6$, and $(3T+2)^2/12-T+1=\frac34T^2+\frac43$. This is the upper bound. An integer $k_0$ nearest to $(3T+4)/6$ lies in $[1,T]$ (for $T=1$ it is $1$; for $T\ge2$, $1\le(3T+4)/6\le T$); as $A_k(T)$ falls short of its maximum by $3(k-\frac{3T+4}6)^2$ and $|k_0-\frac{3T+4}6|\le\frac12$, we get $A_{k_0}(T)\ge\frac34T^2+\frac43-3\cdot\frac14>\frac34T^2$. Finally $P(T)\ge A_1(T)=T+1$.
\end{proof}

\begin{lemma}[gate]\label{lem:gate}
Let $M\ge1$ be an integer, $c\colon\{0,\dots,M\}\to\R$, and $P\ge P(M)$. Put
\[
\Phi(u,S)=\sum_{S_0=0}^{M}c(S_0)\sum_{k=1}^{\max(S_0,1)}\Big[\sigma\Big(\frac{A_k(S_0-S)}P-u\Big)-\sigma\Big(\frac{B_k(S_0-S)}P-u\Big)\Big].
\]
Then $\Phi$ is a sum of $M^2+M+2$ ReLU units with pre-activations affine in $(u,S)$, and
\begin{enumerate}[(a)]
\item $\Phi(u,S)=c(S)\,\sigma(1/P-u)$ for every integer $S\in[0,M]$ and every real $u\ge0$;
\item $\Phi(u,S)=0$ for every real $S\in[0,M]$ and every real $u\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
There are two units for each pair $(S_0,k)$, and $2\sum_{S_0=0}^{M}\max(S_0,1)=2+M(M+1)$.

(b) Let $S\in[0,M]$ be real and $u\ge1$. We show that every pre-activation is at most $1-u\le0$, so that every unit outputs $0$. For $S_0\ge1$ and $1\le k\le S_0$, monotonicity in $\theta$ and $S_0-S\le S_0\le M$ give $A_k(S_0-S)\le A_k(M)\le P(M)\le P$, and the same for $B_k$; here $k\le M$ is used. For $S_0=0$ the two pre-activations are $A_1(-S)/P-u=(1-S)/P-u$ and $B_1(-S)/P-u=-2S/P-u$, and $1-S\le1\le P$ by Lemma~\ref{lem:pair}(iv).

(a) Let $S\in[0,M]$ be an integer and $u\ge0$. Fix $S_0$, put $\theta=S_0-S$, an integer, and consider the inner sum. If $\theta\ge1$, then $S_0\ge\theta\ge1$. By Lemma~\ref{lem:pair}(ii) with $T=S_0$ and $m=\theta$, the units with $k\le\theta$ cancel: $k\mapsto\theta+1-k$ is a bijection of $\{1,\dots,\theta\}$ and $\sigma(A_k(\theta)/P-u)=\sigma(B_{\theta+1-k}(\theta)/P-u)$. The units with $\theta<k\le S_0$ have pre-activation at most $-u\le0$. So the inner sum is $0$. If $\theta\le-1$, every pre-activation is at most $-u\le0$ by Lemma~\ref{lem:pair}(iii), and the inner sum is $0$. If $\theta=0$, Lemma~\ref{lem:pair}(i) with $T=\max(S_0,1)$ leaves the unit $\sigma(A_1(0)/P-u)=\sigma(1/P-u)$, while $\sigma(B_1(0)/P-u)=\sigma(-u)=0$ and all other units vanish. Summing over $S_0$ gives $c(S)\,\sigma(1/P-u)$.
\end{proof}

In words: at an integer $S$ the sum collapses to the single unit $c(S)\,\sigma(1/P-u)$, and once $u\ge1$ every unit is off, whatever the real value of $S$ in $[0,M]$. Part (b) is about a bounded interval of $S$. The discussion in \cite[Appendix~A]{CGKM22} of readouts that depend only on $(u,S)$ asks for vanishing at $u\ge1$ for every real value of the second argument; in the lift only the interval $[0,M]$ occurs.

\section{The lifted networks}\label{sec:lift}

Fix integers $q\ge2$ and $d\ge1$ and put $\delta=2^{-5}/d$, so that $2\delta d=1/16$. All probabilities of sets of reals in this section are for $N(0,1)$.

\paragraph{Intervals (following \cite[Section~3.1]{CGKM22}).} Let $b_1<\dots<b_{q-1}$ be the points that cut $\R$ into consecutive intervals $I_0,\dots,I_{q-1}$ of probability $1/q$ each, and let $\thres(t)=k$ for $t\in I_k$ (the points $b_k$ are assigned to either side). For $1\le k\le q-1$ let $R_k=[\ell_k,r_k]\ni b_k$ have probability $\delta/(2q)$ on each side of $b_k$, and let $S_k=[\ell_k',r_k']\supset R_k$ have probability $\delta/q$ on each side of $b_k$. Since $2\delta/q<1/q$, the intervals $S_k$ are pairwise disjoint, and $S_k\subset I_{k-1}\cup I_k$. Thus $R_k$ is a narrow window around the boundary $b_k$ and $S_k$ a slightly wider one; the side to which $b_k$ is assigned does not matter, as $b_k$ has probability $0$. For $z\in\R^d$ write $\thres(z)=(\thres(z_1),\dots,\thres(z_d))$.

\paragraph{The functions $N_1$ and $N_2$ (following \cite[Lemmas~3.6 and~3.7]{CGKM22}).} Put
\begin{align*}
N_1(t)&=\sum_{k=1}^{q-1}\Big[\sigma\Big(\frac{t-\ell_k}{r_k-\ell_k}\Big)-\sigma\Big(\frac{t-r_k}{r_k-\ell_k}\Big)\Big],\\
N_2(t)&=\sum_{k=1}^{q-1}\Big[\sigma\Big(\frac{t-\ell_k'}{\ell_k-\ell_k'}\Big)-\sigma\Big(\frac{t-\ell_k}{\ell_k-\ell_k'}\Big)-\sigma\Big(\frac{t-r_k}{r_k'-r_k}\Big)+\sigma\Big(\frac{t-r_k'}{r_k'-r_k}\Big)\Big].
\end{align*}
The $k$-th summand of $N_1$ is $0$ to the left of $R_k$, $1$ to the right, and linear on $R_k$ (so $N_1$ is a staircase smoothed on the windows $R_k$); so $N_1$ takes values in $[0,q-1]$ and $N_1(t)=\thres(t)$ for $t\notin\bigcup_kR_k$. The $k$-th summand of $N_2$ is $0$ outside $S_k$, $1$ on $R_k$, and linear on the two pieces of $S_k\setminus R_k$; so $N_2$ takes values in $[0,1]$, $N_2=1$ on $\bigcup_kR_k$ and $N_2=0$ outside $\bigcup_kS_k$. Together they have $6(q-1)$ units. The density of $N(0,1)$ is at most $1/\sqrt{2\pi}$, so each of the lengths $r_k-\ell_k$, $\ell_k-\ell_k'$, $r_k'-r_k$ is at least $\sqrt{2\pi}\,\delta/(2q)$, and every weight above is at most $2q/(\sqrt{2\pi}\,\delta)=64qd/\sqrt{2\pi}\le26qd$, as $64/\sqrt{2\pi}<25.6$. Every end point $e$ above has $|e|\le r_{q-1}'=-\ell_1'$, and $\Pr[t\ge r_{q-1}']=(1-\delta)/q\le e^{-(r_{q-1}')^2/2}$ gives $|e|\le\sqrt{2\ln q+2\ln\frac{32}{31}}\le1+\sqrt{2\ln q}$; so every bias is at most $26qd(1+\sqrt{2\ln q})$ in absolute value.

\begin{definition}[lifted network]\label{def:lift}
Let $a\in\{0,1,2,\dots\}^d$, let $M\ge1$ be an integer with $M\ge(q-1)\sum_ja_j$, let $c\colon\{0,\dots,M\}\to[0,1]$, and let $P=P(M)$. For $z\in\R^d$ put
\[
u(z)=\sum_{j=1}^dN_2(z_j),\qquad S(z)=\sum_{j=1}^da_jN_1(z_j),\qquad F(z)=P\cdot\Phi\big(u(z),S(z)\big),
\]
with $\Phi$ the gate of Lemma~\ref{lem:gate} for $M$, $c$ and $P$. Two cases are used. For $2\le p<q$, $d=n$ and $w\in\Z_q^n$, the network $F_w$ has $a=w$, $M=(q-1)^2n$ and $c=\rho$. For $q=2$ and $J\subseteq\{1,\dots,d\}$, the \emph{lifted parity} $F_J$ has $a$ the indicator vector of $J$, $M=d$ and $c(t)=t\bmod2$.
\end{definition}

We have $u(z)\ge0$ and $S(z)\in[0,M]$ for every $z$, since $N_1\in[0,q-1]$. The function $F$ is a two-hidden-layer ReLU network: the first hidden layer has the $6(q-1)d$ units of $N_1$ and $N_2$ on the $d$ coordinates; $u$ and $S$ are linear in their outputs, so the $M^2+M+2$ pre-activations of $\Phi$ are affine in them; the output is linear. The pre-activation $A_k(S_0-S)/P-u$ has bias $A_k(S_0)/P$ and coefficients $-(3k-2)a_j/P$ on the units of $N_1(z_j)$ and $-1$ on the units of $N_2(z_j)$; for $B_k$ replace $3k-2$ by $3k-1$. Since $k,S_0\le M$ and $P>\frac34M^2$ (Lemma~\ref{lem:pair}(iv)), the biases lie in $[0,1]$, and the coefficients are at most $3Ma_j/P<4a_j/M\le4$: for $1\le k\le\max(S_0,1)$ the numbers $A_k(S_0)$ and $B_k(S_0)$ are concave in $k$, at least $0$ at $k=1$ and at $k=\max(S_0,1)$, and at most $P(S_0)\le P(M)\le P$ (for $S_0=0$ they are $1$ and $0$). The output weights are $\pm P\,c(S_0)$, of absolute value at most $P\le\frac34M^2+\frac43$. This gives the size and weight bounds of Theorem~\ref{thm:main}, and $6d+d^2+d+2=d^2+7d+2$ units for $F_J$.

\begin{lemma}[exact form]\label{lem:exact}
In Definition~\ref{def:lift}, for every $z\in\R^d$,
\[
F(z)=c\big(a\cdot\thres(z)\big)\,\sigma\big(1-P\,u(z)\big).
\]
In particular $F_w(z)=f_w(\thres(z))\,\sigma(1-P\,u(z))\in[0,1)$ and $F_J(z)\in[0,1]$. Moreover, if $x$ is uniform on $\Z_q^d$ and, given $x$, the coordinates $z_j$ are independent with $z_j\sim N(0,1)$ conditioned on $I_{x_j}$, then $z\sim N(0,I_d)$, $\thres(z)=x$ almost surely, and $\Pr[u(z)>0\mid x]\le1/16$ for every $x$.
\end{lemma}

\begin{proof}
If $u(z)\ge1$, then $F(z)=0$ by Lemma~\ref{lem:gate}(b), as $S(z)\in[0,M]$; and $\sigma(1-Pu(z))=0$ because $P\ge1$. If $u(z)<1$, then $N_2(z_j)<1$ for every $j$, so no $z_j$ lies in $\bigcup_kR_k$, so $N_1(z_j)=\thres(z_j)$ and $S(z)=a\cdot\thres(z)$ is an integer in $[0,M]$. Lemma~\ref{lem:gate}(a) gives $F(z)=P\,c(S(z))\,\sigma(1/P-u(z))=c(a\cdot\thres(z))\,\sigma(1-Pu(z))$. For the last sentence: each $I_k$ has probability $1/q$, so $z_j\sim N(0,1)$ and the coordinates are independent. Given $x_j=k$, $N_2(z_j)>0$ forces $z_j\in I_k\cap(S_k\cup S_{k+1})$, of probability at most $2\delta/q$; so $\Pr[N_2(z_j)>0\mid x]\le2\delta$ and $\Pr[u(z)>0\mid x]\le2\delta d=1/16$.
\end{proof}

\section{The reduction}\label{sec:red}

The next lemma collects the three ways the lift is used: a good hypothesis for $F$ gives a good predictor of the label $f(x)$ (part (a)); labels independent of the sample cannot be predicted better than their variance (part (b)); and a statistical query about $F$ is a statistical query about $f$ (part (c)).

\begin{lemma}[transfer]\label{lem:transfer}
Let $F$ be as in Definition~\ref{def:lift}, put $f(x)=c(a\cdot x)$ for $x\in\Z_q^d$, and let $(x,z)$ be distributed as in Lemma~\ref{lem:exact}. For $\hat f\colon\R^d\to\R$ let $g(z)$ be $\hat f(z)$ clipped to $[0,1]$ if $u(z)=0$, and $g(z)=1/2$ otherwise.
\begin{enumerate}[(a)]
\item If $\E_z[(\hat f(z)-F(z))^2]\le1/100$, then $\E[(g(z)-f(x))^2]\le\frac1{100}+\frac1{64}=\frac{41}{1600}$.
\item If $y\in[0,1]$ is a random variable independent of $(x,z)$ and of $\hat f$, then $\E[(g(z)-y)^2]\ge\Var(y)$.
\item For $\varphi\colon\R^d\times\R\to[-1,1]$ put $\tilde\varphi(x,y)=\E[\varphi(z,y\,\sigma(1-P\,u(z)))\mid x]$. Then $\E_x[\tilde\varphi(x,f(x))]=\E_{z\sim N(0,I_d)}[\varphi(z,F(z))]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Where $u(z)=0$, Lemma~\ref{lem:exact} gives $F(z)=f(x)\in[0,1]$, and clipping to $[0,1]$ does not increase the distance to $F(z)$. Where $u(z)>0$, $(g(z)-f(x))^2\le1/4$. Hence $\E[(g(z)-f(x))^2]\le\E[(\hat f(z)-F(z))^2]+\frac14\Pr[u(z)>0]\le\frac1{100}+\frac14\cdot\frac1{16}$. (b) Condition on $z$ and $\hat f$: for a constant $g$, $\E[(g-y)^2]\ge\Var(y)$. (c) By Lemma~\ref{lem:exact}, $f(x)\,\sigma(1-Pu(z))=F(z)$ almost surely and $z\sim N(0,I_d)$.
\end{proof}

\begin{lemma}[variance of the rounding map]\label{lem:var}
For every odd prime $q$ and every $2\le p<q$: $V_{p,q}\ge\frac9{200}$ and $(1-\frac1q)V_{p,q}\ge\frac9{250}$. Moreover $V_{2,q}=(q^2-1)/(16q^2)$.
\end{lemma}

Theorem~\ref{thm:main} uses the first bound, and Section~\ref{sec:sq} the second (there $\E_x\Var_wf_w(x)\ge(1-q^{-n})V_{p,q}$). The proof is in Appendix~A.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The size and weight bounds were shown after Definition~\ref{def:lift}, with $d=n$. The law $\nu$ has variance at least $9/200$: the uniform law on $\frac1p\Z_p$ has variance $(1-p^{-2})/12\ge1/16$, and for prime $q$ (which is odd, as $q>p\ge2$) the law of $\rho(U)$ has variance $V_{p,q}\ge9/200$ by Lemma~\ref{lem:var}.

\emph{Sample map.} Given a sample $(x,y)$, $\mathcal B$ draws $z$ as in Lemma~\ref{lem:exact} and forms $(z,\tilde y)$ with $\tilde y=y\,\sigma(1-P\,u(z))$. If $y=f_w(x)$, then $\tilde y=F_w(z)$ by Lemma~\ref{lem:exact}, and $(z,\tilde y)$ is distributed exactly as a sample of $F_w$ over $N(0,I_n)$.

\emph{The distinguisher.} $\mathcal B$ converts its first $m$ samples and gives them to $\mathcal A$. If $\mathcal A$ returns no hypothesis, $\mathcal B$ rejects. Otherwise, with $g$ as in Lemma~\ref{lem:transfer}, it converts the remaining $N=11000n$ samples $(x_i,y_i)$ to points $z_i$, computes the average $\hat L$ of $(g(z_i)-y_i)^2\in[0,1]$, and accepts if and only if $\hat L<0.0353$. Conditionally on the first $m$ samples and the coins of $\mathcal A$, the $N$ terms are independent with mean $L=\E[(g(z)-y)^2]$, and Hoeffding's inequality \cite{Hoe63} (in the form of \cite[Theorem~2.2.6]{Ver18}) gives $\Pr[\hat L-L\ge t]\le e^{-2Nt^2}$ and $\Pr[L-\hat L\ge t]\le e^{-2Nt^2}$; with $t=0.0096$, $2Nt^2=2.02752\,n\ge2n$. (On LWR samples $L\le0.025625$ and on null samples $L\ge0.045$, as shown next; the threshold $0.0353$ is more than $t$ away from both, and $N$ is chosen so that $2Nt^2\ge2n$.)

\emph{LWR samples.} $\mathcal A$ succeeds with probability at least $2/3$ for every $w$, hence for the uniform secret. On that event $L\le41/1600=0.025625$ by Lemma~\ref{lem:transfer}(a), and $\hat L<0.025625+0.0096<0.0353$ except with probability $e^{-2n}$. So $\mathcal B$ accepts with probability at least $2/3-e^{-2n}$.

\emph{Null samples.} Whatever $\mathcal A$ returns, the labels $y_i$ are independent of it and of $(x_i,z_i)$, so $L\ge\Var(\nu)\ge0.045$ by Lemma~\ref{lem:transfer}(b), and $\hat L>0.045-0.0096>0.0353$ except with probability $e^{-2n}$. So $\mathcal B$ accepts with probability at most $e^{-2n}$.

The advantage is at least $2/3-2e^{-2n}$. Each conversion draws $n$ conditioned Gaussians and evaluates $u(z)$, a sum of $n$ piecewise linear functions with $O(q)$ pieces; $P=P(M)$ is a maximum of $2M$ numbers.
\end{proof}

With a sampler whose output is within total variation $\vartheta$ of the exact law of a converted sample, the advantage changes by at most $2(m+11000n)\vartheta$. The constants $1/100$ and $2/3$ are not optimized: the proof works for every loss $\varepsilon$ and mask probability $\beta$ with $\varepsilon+\beta/4<\Var(\nu)$, with $\delta$, $N$ and the threshold adjusted.

\begin{proof}[Proof of Proposition~\ref{prop:bias}]
Let $n_i$ be the number of $t\in\Z_q$ with $\rho(t)=i/p$. If $p$ divides $q$, put $s=q/p$; then $\frac pq t=t/s$, the value $t/s$ is a tie exactly for $t\equiv s/2\pmod s$ with $s$ even, and label $i$ receives the $s-1$ residues $t$ with $|t-is|<s/2$ (read modulo $q$) when $s$ is even, and the $s$ residues with $|t-is|\le(s-1)/2$ when $s$ is odd. So for odd $s$ the law is uniform. For even $s$ there are $p$ ties, the tie between labels $i$ and $i+1$ (indices modulo $p$) goes to one of them, and the law is uniform exactly when every label receives one tie; on a cycle this happens only if all ties go up or all go down. If $p$ does not divide $q$, no $n_i$ equals $q/p$. For example, for $q=6$ and $p=3$ ($s=2$) the values $t/2$, $t=0,\dots,5$, have ties at $t=1,3,5$; rounding every tie up gives the labels $p\rho(t)=0,1,1,2,2,0$, which are uniform, while rounding every tie to the even integer gives $0,0,1,2,2,2$, which are not.

In every non-uniform case some $i$ has $pn_i\ne q$, so $|n_i/q-1/p|\ge1/(pq)$. The distinguisher accepts if and only if the frequency $\hat\pi$ of the label $i/p$ among $N=8p^2q^2n$ samples has $|\hat\pi-1/p|\ge1/(2pq)$. If the entries of $w$ and $q$ have greatest common divisor $1$, then $w\cdot x$ is uniform modulo $q$ and the label $i/p$ has probability $n_i/q$. The secrets without this property all have every entry divisible by some prime $r$ dividing $q$; their fraction is at most $\sum_{r}r^{-n}\le2^{-n}\log_2q$. By Hoeffding's inequality $|\hat\pi-\E\hat\pi|<1/(2pq)$ except with probability $2e^{-2N/(4p^2q^2)}=2e^{-4n}$. So the distinguisher accepts LWR samples with probability at least $1-2^{-n}\log_2q-2e^{-4n}$ and null samples with probability at most $2e^{-4n}$.
\end{proof}

\section{Statistical-query lower bounds}\label{sec:sq}

The idea of the next lemma: if the labels at two random points are independent for most pairs of points, then the answer to any query varies little with the target, so an oracle can answer every query by its average over the targets, and the learner learns little about the target.

\begin{lemma}\label{lem:pairwise}
In the setting of Definition~\ref{def:lift}, with $q$, $d$ and $M$ fixed, let $(a_w,c_w)$, $w\in W$, be a finite family of pairs as in Definition~\ref{def:lift} ($a_w\in\{0,1,2,\dots\}^d$ with $(q-1)\sum_ja_{w,j}\le M$, and $c_w\colon\{0,\dots,M\}\to[0,1]$), with lifted networks $F_w$ and $f_w(x)=c_w(a_w\cdot x)$. Let $w$ be uniform on $W$ and let $x,x'$ be independent and uniform on $\Z_q^d$. Call $(x,x')$ \emph{dependent} if the random variables $f_w(x)$ and $f_w(x')$ of $w$ are not independent. Suppose that
\[
\Pr_{x,x'}\big[(x,x')\text{ is dependent}\big]\le\eta,
\qquad
\E_x\Var_w f_w(x)\ \ge\ \tfrac{41}{1600}+\tau_0
\]
for some $\eta>0$ and $\tau_0>0$. Then every statistical-query learner of $\{F_w:w\in W\}$ with $Q$ queries of tolerance $\tau$ satisfies $Q\ge\tau^2\big(\frac1{3\eta}-\frac1{\tau_0^2}\big)$.
\end{lemma}

\begin{proof}
For $\psi\colon\Z_q^d\times[0,1]\to[-1,1]$ put $\alpha_w(\psi)=\E_x[\psi(x,f_w(x))]$ and $\bar\alpha(\psi)=\E_w[\alpha_w(\psi)]$.

\emph{Step 1.} With $\psi_1(x)=\E_w[\psi(x,f_w(x))]$ we have $\bar\alpha(\psi)=\E_x[\psi_1(x)]$ and
\[
\Var_w(\alpha_w(\psi))=\E_{x,x'}\Big[\E_w\big[\psi(x,f_w(x))\,\psi(x',f_w(x'))\big]-\psi_1(x)\psi_1(x')\Big].
\]
The bracket is $0$ when $f_w(x)$ and $f_w(x')$ are independent, and at most $2$ in absolute value always. So $\Var_w(\alpha_w(\psi))\le2\eta$, and by Chebyshev's inequality $\Pr_w[|\alpha_w(\psi)-\bar\alpha(\psi)|\ge t]\le2\eta/t^2$ for every $t>0$.

\emph{Step 2.} Fix the coins $r$ of the learner and run it, answering each query $\varphi$ by $\bar\alpha(\tilde\varphi)$, with $\tilde\varphi$ as in Lemma~\ref{lem:transfer}(c) (the value $P\,u(z)$ is the same for all $w$). This reference run asks queries $\varphi_1,\dots,\varphi_{Q'}$, $Q'\le Q$, and outputs $\hat f_r$; all depend only on $r$. Let $G_r$ be the set of $w$ with $|\alpha_w(\tilde\varphi_k)-\bar\alpha(\tilde\varphi_k)|\le\tau$ for every $k$; by Step 1, $\Pr_w[w\notin G_r]\le2\eta Q/\tau^2$. For each $w$ consider the oracle $O_w$ that answers $\varphi$ by $\bar\alpha(\tilde\varphi)$ if this is within $\tau$ of $\alpha_w(\tilde\varphi)$, and by $\alpha_w(\tilde\varphi)$ otherwise. By Lemma~\ref{lem:transfer}(c), $\alpha_w(\tilde\varphi)=\E_z[\varphi(z,F_w(z))]$, so $O_w$ is valid for $F_w$. For $w\in G_r$ the run with coins $r$ against $O_w$ is the reference run, query by query, and outputs $\hat f_r$.

\emph{Step 3.} Let $g_r$ be built from $\hat f_r$ as in Lemma~\ref{lem:transfer}, $\hat g_r(x)=\E[g_r(z)\mid x]\in[0,1]$, and $\psi_r(x,y)=(\hat g_r(x)-y)^2\in[0,1]$. For every $x$, $\E_w[(\hat g_r(x)-f_w(x))^2]\ge\Var_wf_w(x)$, so $\bar\alpha(\psi_r)\ge\frac{41}{1600}+\tau_0$. If $\hat f_r$ has loss at most $1/100$ against $F_w$, then $\alpha_w(\psi_r)\le\E[(g_r(z)-f_w(x))^2]\le\frac{41}{1600}$ by Jensen's inequality ($(\E[g_r(z)\mid x]-y)^2\le\E[(g_r(z)-y)^2\mid x]$) and Lemma~\ref{lem:transfer}(a). By Step 1 with $t=\tau_0$, the set of such $w$ has probability at most $2\eta/\tau_0^2$. (The function $\psi_r$ is used only in this count; the learner does not ask it.)

\emph{Step 4.} For uniform $w$ and random coins, against $O_w$ the learner succeeds with probability at most $\Pr[w\notin G_r]+\Pr[\hat f_r\text{ has loss at most }1/100\text{ against }F_w]\le2\eta Q/\tau^2+2\eta/\tau_0^2$, and at least $2/3$ by Definition~\ref{def:sq}. Rearranging gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sq}(a)]
Take $W=\Z_q^n$ with the pairs $(w,\rho)$. If $x,x'$ are linearly independent over the field $\Z_q$, then $w\mapsto(w\cdot x,w\cdot x')\bmod q$ is a surjective linear map $\Z_q^n\to\Z_q^2$, so the pair is uniform on $\Z_q^2$ and $f_w(x),f_w(x')$ are independent. The pair $(x,x')$ is linearly dependent only if $x=0$ ($q^n$ pairs), or $x\ne0$ and $x'$ is one of the $q$ multiples of $x$ ($(q^n-1)q$ pairs): probability $(q^n+(q^n-1)q)/q^{2n}\le(q+1)/q^n=:\eta$. For $x\ne0$, $w\cdot x$ is uniform modulo $q$ and $\Var_wf_w(x)=V_{p,q}$; so $\E_x\Var_wf_w(x)\ge(1-q^{-n})V_{p,q}\ge(1-\frac1q)V_{p,q}\ge\frac9{250}$ by Lemma~\ref{lem:var}. Lemma~\ref{lem:pairwise} applies with $\tau_0=\frac9{250}-\frac{41}{1600}=\frac{83}{8000}$, and $\tau_0^{-2}=(8000/83)^2<9291<10^4$. Finally $q+1\le\frac43q$ for $q\ge3$.
\end{proof}

For composite $q$ the pair $(w\cdot x,w\cdot x')$ is uniform on a subgroup of $\Z_q^2$ that depends on $(x,x')$, and the two labels can be dependent on a larger set of pairs. Appendix~B proves:

\begin{lemma}\label{lem:comp}
Let $q$, $p$, the tie rule and $\mu$ be as in Theorem~\ref{thm:sq}(b), and let $n\ge2$. For $W=\Z_q^n$ and the pairs $(w,\rho)$, the hypotheses of Lemma~\ref{lem:pairwise} hold with $\eta=\frac32\,\omega(p)\,\mu^{-(n-1)}$ and $\tau_0=\frac{107}{8000}$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:sq}(b)]
By Lemmas~\ref{lem:pairwise} and~\ref{lem:comp}, $Q\ge\tau^2\big(2\mu^{n-1}/(9\,\omega(p))-(8000/107)^2\big)$, and $(8000/107)^2<5591<10^4$.
\end{proof}

\begin{theorem}[{\cite[Theorem~4.3]{CGKM22}, citing \cite{Kea98,BFJKMR94}}]\label{thm:parity}
There is an absolute constant $c_0>0$ such that the following holds. Consider an algorithm with statistical-query access either to the pairs $(x,y)$ with $x$ uniform on $\{0,1\}^d$ and $y=\sum_{j\in J}x_j\bmod2$ for an unknown $J\subseteq\{1,\dots,d\}$, or to the pairs with $y$ uniform on $\{0,1\}$ and independent of $x$. If it distinguishes the two cases with probability $2/3$ using queries of tolerance $\tau$, then it asks at least $c_0\,2^d\tau^2$ queries.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:sq}(c)]
Here $q=2$, $f_J(x)=\sum_{j\in J}x_j\bmod2$, and Lemma~\ref{lem:exact} gives $F_J(z)=f_J(\thres(z))\,\sigma(1-Pu(z))$. Put $\tau'=\min(\tau,1/100)$. Given statistical-query access to pairs $(x,y)$ at tolerance $\tau'$, run the learner, answering each query $\varphi$ by the oracle's answer to $\tilde\varphi$ of Lemma~\ref{lem:transfer}(c); if the pairs are $(x,f_J(x))$, these answers are valid for $F_J$ at tolerance $\tau$. Then ask the query $\psi(x,y)=(\hat g(x)-y)^2\in[0,1]$, with $\hat g(x)=\E[g(z)\mid x]$ built from the learner's hypothesis, and say ``parity'' if and only if the learner has output a hypothesis and the answer is below $0.1$. Under parity labels, with probability at least $2/3$ the hypothesis has loss at most $1/100$, and then $\E_x[\psi(x,f_J(x))]\le\frac{41}{1600}$ by Lemma~\ref{lem:transfer}(a), so the answer is below $\frac{41}{1600}+\frac1{100}<0.036$. Under uniform labels $\E[\psi]\ge\Var(y)=1/4$ by the argument of Lemma~\ref{lem:transfer}(b), so the answer is above $\frac14-\frac1{100}=0.24$; the threshold $0.1$ lies between. These $Q+1$ queries of tolerance $\tau'$ distinguish the two cases with probability $2/3$, and Theorem~\ref{thm:parity} gives $Q+1\ge c_0\,2^d\tau'^2$.
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found the gate and proved the reduction and the statistical-query bounds; Claude Fable 5.2 wrote this note and the hand proof of the variance lemma. Separate Claude Opus 5.5 instances re-derived the statements and proofs, some of them from the statements alone, and recomputed the constants with their own exact-arithmetic programs. Google's Gemini read an earlier write-up of the reduction and of the bounds for prime modulus. These checks are not peer review; no human referee has checked the proofs.

\appendix

\section{Variance of the rounding map for prime modulus}

Here we prove Lemma~\ref{lem:var}. Let $q$ be an odd prime and $2\le p<q$. No value $\frac pq t$ with $t\in\{0,\dots,q-1\}$ is a tie: $\frac pqt=j+\frac12$ means $2pt=(2j+1)q$; the odd prime $q>p$ does not divide $2p$, so $q$ divides $t$, so $t=0$, which is not a solution. Hence $\rho$ does not depend on the tie rule.

\begin{lemma}\label{lem:AB}
For every odd prime $q$ and every $2\le p<q$:
\begin{enumerate}[(A)]
\item $V_{p,q}\ \ge\ \big(1-\frac1p\big)^2\big(1-\frac1{q^2}\big)\frac1{12}$;
\item $V_{p,q}\ \ge\ \big(1-\frac1{p^2}\big)\big(1-\frac pq\big)\frac1{12}-\frac{p^2}{16q^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $h=q/(2p)$, which is not an integer, and let $I$ be the set of the $q$ integers $t$ with $-h<t<q-h$. Each residue $U$ modulo $q$ has exactly one representative $t\in I$. For $t\in I$ we have $\frac pqt\in(-\frac12,p-\frac12)$, so $j(t):=\rnd{\frac pqt}\in\{0,\dots,p-1\}$, and $\rho(U)=j(t)/p$: for $t\ge0$ this is the definition, and for $t<0$ we have $U=t+q$ and $\rnd{\frac pq(t+q)}=j(t)+p$.

(A) Put $Y=t/q$ and $e=\rho(U)-Y=-\kappa/p$ with $\kappa=\frac pqt-j(t)\in(-\frac12,\frac12)$. Since $t$ is uniform on $q$ consecutive integers, $\Var(Y)=(q^2-1)/(12q^2)$. The number $\kappa$ depends only on $pt\bmod q$, and $t\mapsto pt\bmod q$ is a bijection from $I$ to $\Z_q$, as $q$ is prime and $p<q$; so $\kappa$ takes each value $i/q$, $|i|\le(q-1)/2$, once, and $\E[e^2]=\frac1{p^2}\cdot\frac1q\sum_{|i|\le(q-1)/2}\Big(\frac iq\Big)^2=\frac{q^2-1}{12\,p^2q^2}$. By Minkowski's inequality in $L^2$, $\sqrt{V_{p,q}}\ge\sqrt{\Var(Y)}-\sqrt{\Var(e)}\ge\sqrt{\Var(Y)}-\sqrt{\E[e^2]}=\big(1-\frac1p\big)\sqrt{\Var(Y)}\ge0$. Squaring gives (A).

(B) For $0\le k\le p-1$ the $t\in I$ with $j(t)=k$ are the integers in the open interval $\big((k-\frac12)\frac qp,(k+\frac12)\frac qp\big)$, whose length $q/p$ is not an integer and whose end points are not integers. Such an interval contains $\lfloor q/p\rfloor$ or $\lceil q/p\rceil$ integers. So $\pi_k:=\Pr[\rho(U)=k/p]=\frac1p+e_k$ with $|e_k|<\frac1q$ and $\sum_ke_k=0$. Let $K=p\,\rho(U)$ and $\bar k=(p-1)/2$. Then $\Var(K)=\sum_k\pi_k(k-\bar k)^2-(\E K-\bar k)^2$, where
\begin{align*}
\sum_k\pi_k(k-\bar k)^2&\ \ge\ \Big(\frac1p-\frac1q\Big)\sum_k(k-\bar k)^2=\Big(1-\frac pq\Big)\frac{p^2-1}{12},\\
|\E K-\bar k|&=\Big|\sum_ke_k(k-\bar k)\Big|<\frac1q\sum_k|k-\bar k|\le\frac{p^2}{4q}.
\end{align*}
Dividing $\Var(K)\ge(1-\frac pq)\frac{p^2-1}{12}-\frac{p^4}{16q^2}$ by $p^2$ gives (B).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:var}]
Write $V=V_{p,q}$. The cases below cover all $2\le p<q$ with $q$ an odd prime.

\emph{$p=2$.} We have $\rho(t)=\frac12$ exactly when $\frac q4<t<\frac{3q}4$. This open interval of length $q/2$ with non-integer end points contains $(q-1)/2$ or $(q+1)/2$ integers, so $\pi:=\Pr[\rho(U)=\frac12]$ has $|\pi-\frac12|=\frac1{2q}$ and $V=\frac14\pi(1-\pi)=\frac14\big(\frac14-\frac1{4q^2}\big)=\frac{q^2-1}{16q^2}$. Thus $V\ge\frac1{18}>\frac9{200}$; and $(1-\frac1q)V=\frac1{27}>\frac9{250}$ for $q=3$, while for $q\ge5$, $(1-\frac1q)V\ge\frac45\cdot\frac{24}{25}\cdot\frac1{16}=\frac6{125}>\frac9{250}$.

Bound (B) is too weak for $p=3$ and $q\in\{5,7\}$; these two cases are done by listing the labels.

\emph{$p=3$, $q=5$.} The labels $3\rho(t)$ for $t=0,\dots,4$ are $0,1,1,2,2$, so $V=\frac19\big(2-\frac{36}{25}\big)=\frac{14}{225}>\frac9{200}$ and $\frac45V=\frac{56}{1125}>\frac9{250}$.

\emph{$p=3$, $q=7$.} The labels for $t=0,\dots,6$ are $0,0,1,1,2,2,0$, so $V=\frac19\big(\frac{10}7-\frac{36}{49}\big)=\frac{34}{441}>\frac9{200}$ and $\frac67V=\frac{68}{1029}>\frac9{250}$.

\emph{$p=3$, $q\ge11$.} By (B), $V\ge\frac2{27}\big(1-\frac3q\big)-\frac9{16q^2}$, which increases with $q$ and equals $\frac{2573}{52272}>\frac9{200}$ at $q=11$; and $(1-\frac1q)V\ge\frac{10}{11}\cdot\frac{2573}{52272}=\frac{12865}{287496}>\frac9{250}$.

\emph{$p\ge4$.} Then $q\ge5$, and by (A), $V\ge\frac9{16}\cdot\frac{24}{25}\cdot\frac1{12}=\frac9{200}$ and $(1-\frac1q)V\ge\frac45\cdot\frac9{200}=\frac9{250}$.
\end{proof}

\section{Composite modulus}

Here we prove Lemma~\ref{lem:comp}. Throughout, $q$ is composite, $p$ divides $q$, $2\le p<q$, $s=q/p\ge2$, and if $s$ is even every tie is rounded up, or every tie is rounded down. For a prime $r$ dividing $p$ put $j_r=v_r(s)+1$; then $r^{j_r}$ divides $q$, and $\mu=\min_rr^{j_r}$. As before $W=\Z_q^n$, $f_w(x)=\rho(w\cdot x)$, $w$ is uniform on $\Z_q^n$ and $x,x'$ are independent and uniform on $\Z_q^n$.

\begin{lemma}[labels are arcs]\label{lem:arc}
There is an integer $\gamma\in\{0,\dots,s-1\}$ with $p\,\rho(t)=\lfloor((t+\gamma)\bmod q)/s\rfloor$ for every $t\in\Z_q$. Consequently, for every divisor $k$ of $s$, the label $\rho$ is uniform on $\frac1p\Z_p$ on every coset of the subgroup $k\Z_q$ of $\Z_q$.
\end{lemma}

\begin{proof}
Let $0\le t<q$; then $\frac pqt=t/s$. If ties are rounded up, or $s$ is odd, then $\rnd{t/s}=\lfloor t/s+\frac12\rfloor=\lfloor(t+\lfloor s/2\rfloor)/s\rfloor$: for even $s$ this is immediate, and for odd $s$ it holds because $\lfloor(m+\frac12)/s\rfloor=\lfloor m/s\rfloor$ for the integer $m=t+(s-1)/2$. If $s$ is even and ties are rounded down, $\rnd{t/s}=\lceil(t-s/2)/s\rceil=\lfloor(t+s/2-1)/s\rfloor$. So $\rnd{t/s}=\lfloor(t+\gamma)/s\rfloor$ with $\gamma=\lfloor s/2\rfloor$ or $\gamma=s/2-1$. This value lies in $\{0,\dots,p\}$ and equals $p$ exactly when $t+\gamma\ge q$; then $t+\gamma-q<s$, and the formula of the lemma gives $0\equiv p\pmod p$. For example, for $q=6$ and $p=3$ with ties rounded up, $s=2$, $\gamma=1$ and the labels $p\rho(t)$, $t=0,\dots,5$, are $0,1,1,2,2,0$. For the second statement, label $i$ is taken on $s$ cyclically consecutive residues. A coset of $k\Z_q$, where $k$ divides $q$, contains exactly one of every $k$ cyclically consecutive residues, hence exactly $s/k$ of the residues with label $i$, for each of the $p$ labels.
\end{proof}

For $x,x'\in\Z_q^n$ let $H=\{(w\cdot x,w\cdot x')\bmod q:w\in\Z_q^n\}$, the subgroup of $\Z_q^2$ generated by the $n$ columns $(x_i,x_i')$. For uniform $w$ the pair $(w\cdot x,w\cdot x')$ is uniform on $H$.

\begin{lemma}\label{lem:ind}
If $(0,s)\in H$, then $f_w(x)$ and $f_w(x')$ are independent.
\end{lemma}

\begin{proof}
The set $\{b:(0,b)\in H\}$ is a subgroup of $\Z_q$ that contains $s$, so it is $k\Z_q$ for a divisor $k$ of $s$. Given the first coordinate of the pair, the second is uniform on a coset of $k\Z_q$, so by Lemma~\ref{lem:arc} its label is uniform on $\frac1p\Z_p$ whatever the first coordinate is. Hence $f_w(x')$ is independent of $w\cdot x$, and of $f_w(x)$.
\end{proof}

\begin{lemma}\label{lem:count}
$\Pr_{x,x'}[(0,s)\notin H]\ \le\ \sum_{r\mid p,\ r\ \mathrm{prime}}\big(1+\tfrac1r\big)\,r^{-j_r(n-1)}\ \le\ \tfrac32\,\omega(p)\,\mu^{-(n-1)}$.
\end{lemma}

\begin{proof}
Let $G=\Z_q^2$ and let $\lambda\colon G\to G/H$ be the quotient map. Suppose $(0,s)\notin H$. The element $(0,s)$ has order $p$ in $G$, so $g=\lambda(0,s)\ne0$ has order dividing $p$, and for some prime $r$ dividing $p$ the $r$-primary component $g_r$ of $g$ is non-zero. Let $h$ be the $r$-primary component of $\lambda(0,1)$ and write $s=r^{v}s'$ with $v=v_r(s)$ and $r\nmid s'$. Then $g_r=s\,h\ne0$, so $r^{v}h\ne0$, and $h$ has order at least $r^{v+1}=r^{j_r}$. A finite abelian $r$-group with an element of order at least $r^{j_r}$ has a cyclic direct factor of order at least $r^{j_r}$ (an element of maximal order generates a direct summand), hence maps onto $\Z_{r^{j_r}}$. Composing with $\lambda$ and the projection to the $r$-primary part, we get a surjective homomorphism $\phi\colon G\to\Z_{r^{j_r}}$ with $H\subseteq\ker\phi$.

Now count. A homomorphism $G\to\Z_{r^{j}}$, $j=j_r$, is given by the images of $(1,0)$ and $(0,1)$, which are arbitrary because $r^{j}$ divides $q$; it is surjective exactly when one of the two images is a unit, so there are $r^{2j}-r^{2j-2}$ surjections. Two surjections have the same kernel exactly when they differ by an automorphism of $\Z_{r^{j}}$, and there are $r^{j}-r^{j-1}$ automorphisms; so there are $r^{j-1}(r+1)$ kernels, each of index $r^{j}$ in $G$. The columns $(x_i,x_i')$ are independent and uniform on $G$, so $H$ lies in a given kernel with probability $r^{-jn}$. The union bound over the kernels and over $r$ gives $\sum_rr^{j_r-1}(r+1)\,r^{-j_rn}$, which is the middle expression. The last inequality uses $1+\frac1r\le\frac32$ and $r^{j_r}\ge\mu$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:comp}]
By Lemmas~\ref{lem:ind} and~\ref{lem:count}, the labels $f_w(x),f_w(x')$ fail to be independent with probability at most $\frac32\,\omega(p)\,\mu^{-(n-1)}=\eta$.

For the variance, fix $x$ and let $g$ be the greatest common divisor of $x_1,\dots,x_n$ and $q$; then $w\cdot x$ is uniform on $g\Z_q$. If $g$ divides $s$, Lemma~\ref{lem:arc} shows that $f_w(x)$ is uniform on $\frac1p\Z_p$, with variance $(p^2-1)/(12p^2)$. If $g$ does not divide $s$, some prime $r$ has $v_r(g)>v_r(s)$; as $g$ divides $q$ this forces $r\mid p$, and $r^{j_r}$ divides every $x_i$, which has probability $r^{-j_rn}\le r^{-2}$ since $n\ge2$. Hence
\[
\E_x\Var_wf_w(x)\ \ge\ \Big(1-\sum_{r\mid p}r^{-2}\Big)\frac{p^2-1}{12p^2}.
\]
If $p$ is a power of $2$ this is at least $\frac34\cdot\frac34\cdot\frac1{12}=\frac3{64}$. Otherwise $p\ge3$, $\frac{p^2-1}{12p^2}\ge\frac2{27}$, and, as every prime other than $2,3,5,7$ is an odd number $2i+1$ with $i\ge5$, the sum is at most $\frac14+\frac19+\frac1{25}+\frac1{49}+\sum_{i\ge5}(2i+1)^{-2}<0.4216+\frac1{20}$, because $(2i+1)^{-2}<\frac14\big(\frac1i-\frac1{i+1}\big)$; so the right side is at least $0.5284\cdot\frac2{27}>\frac{39}{1000}$. In both cases $\E_x\Var_wf_w(x)\ge\frac{39}{1000}=\frac{41}{1600}+\frac{107}{8000}$.
\end{proof}

\end{document}